\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Liouville Theorem for Symphonic Maps from Gradient Ricci Solitons},pdfauthor={Xiangzhi Cao}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\newcommand{\Es}{E_{\mathrm{sym}}}
\newcommand{\Ss}{S_{\mathrm{sym}}}
\newcommand{\ts}{\tau_{\mathrm{sym}}}
\newcommand{\D}{\mathcal D}
\newcommand{\dv}{\,dv_g}
\newcommand{\R}{\mathbb R}
\title{A Liouville Theorem for Symphonic Maps\\from Gradient Ricci Solitons}
\author{Xiangzhi Cao\thanks{Nanjing Xiaozhuang University, Nanjing, China. Email: \href{mailto:aaa7756kijlp@163.com}{\texttt{aaa7756kijlp@163.com}}.}}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a self-contained proof of a Liouville criterion for smooth symphonic
maps from complete noncompact gradient Ricci solitons. The criterion is
expressed by the sign of a tensor determined by the Ricci curvature of the
domain. Under an annular energy condition, definiteness implies constancy,
while semidefiniteness yields a pointwise rank restriction. Bounded Ricci
curvature and finite symphonic energy suffice for the annular condition.
The proof includes the first variation, the stress-energy conservation law,
the cutoff argument, and the pointwise algebra. No Bochner formula or
curvature assumption on the target is used.
\end{abstract}

\section{Statement of the theorem}
Let $(M^m,g)$ and $(N,h)$ be smooth Riemannian manifolds. All norms, traces,
and tensor contractions on the domain are taken with respect to $g$.
For a smooth map $\phi:M\to N$, put
\begin{equation}\label{eq:energy}
 A=\phi^*h,\qquad q=|A|_g^2,\qquad
 \Es(\phi;\Omega)=\frac14\int_\Omega q\dv,
\end{equation}
where $\Omega$ is a relatively compact domain. In a local $g$-orthonormal
frame $\{e_i\}_{i=1}^m$,
\[
 A_{ij}=h\bigl(d\phi(e_i),d\phi(e_j)\bigr),
 \qquad q=\sum_{i,j=1}^m A_{ij}^2.
\]
The map $\phi$ is called \emph{symphonic} if it is critical for
\eqref{eq:energy} under all smooth compactly supported variations. This
definition is local and does not require finite total energy.

\begin{theorem}[Liouville criterion and semidefinite rigidity]\label{thm:main}
Let $(M^m,g,f)$ be a complete, connected, noncompact gradient Ricci soliton
without boundary, satisfying
\begin{equation}\label{eq:soliton}
 \Ric_g+\nabla^2f=\lambda g,\qquad\lambda\in\R.
\end{equation}
Let $(N,h)$ be any Riemannian manifold, and let $\phi:M\to N$ be a smooth
symphonic map. Fix $o\in M$, write $B_R=B_R(o)$, and suppose that
\begin{equation}\label{eq:tail}
 \lim_{R\to\infty}\frac1R
 \int_{B_{2R}\setminus B_R}|\nabla f|\,q\dv=0.
\end{equation}
Define
\begin{equation}\label{eq:D}
 \D=\bigl[\lambda(m-4)-\Scal_g\bigr]g+4\Ric_g.
\end{equation}
Then the following conclusions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item If $\D$ is positive definite at every point of $M$, or negative
definite at every point of $M$, then $\phi$ is constant.
\item If $\D$ is positive semidefinite throughout $M$, or negative
semidefinite throughout $M$, then
\begin{equation}\label{eq:rank}
 d\phi\circ\D^\sharp=0,\qquad
 \rank d\phi_x\le\dim\ker\D^\sharp_x\quad(x\in M),
\end{equation}
where $g(\D^\sharp X,Y)=\D(X,Y)$.
\end{enumerate}
No completeness or curvature condition on the target is required. The
definiteness in \textup{(i)} need not have a uniform lower bound in absolute
value. The sign in each alternative is fixed throughout $M$.
\end{theorem}

\begin{corollary}[Finite-energy version]\label{cor:finite}
Let $(M,g,f)$ and $\phi:M\to N$ satisfy the geometric and symphonic-map
assumptions of Theorem~\ref{thm:main}, without assuming \eqref{eq:tail}.
Suppose instead that
\begin{equation}\label{eq:finite}
 \sup_M|\Ric_g|_g<\infty,\qquad
 \Es(\phi)=\frac14\int_Mq\dv<\infty.
\end{equation}
Then \eqref{eq:tail} holds. Consequently, both conclusions of
Theorem~\ref{thm:main} apply. In particular, if $\D$ is everywhere positive
definite or everywhere negative definite, then $\phi$ is constant.
\end{corollary}
The identities needed for the theorem are established below. The theorem
is proved in Section~\ref{sec:mainproof}, and its finite-energy corollary
in Section~\ref{sec:finiteproof}.

\section{The symphonic equation and stress-energy tensor}
Write $\nabla^\phi$ for the pullback connection on $\phi^{-1}TN$. Define
\[
 B(X,Y)=(\nabla d\phi)(X,Y)
 =\nabla_X^\phi\bigl(d\phi(Y)\bigr)-d\phi(\nabla_XY).
\]
The torsion-free property of the Levi-Civita connections gives
$B(X,Y)=B(Y,X)$. Indeed, its local coordinate expression is
\[
 B^\alpha_{ij}=\partial_i\partial_j\phi^\alpha
 -\Gamma^k_{ij}\partial_k\phi^\alpha
 +\Gamma^\alpha_{\beta\gamma}(\phi)
   \partial_i\phi^\beta\partial_j\phi^\gamma,
\]
which is symmetric in $i,j$. Define the bundle-valued one-form
\begin{equation}\label{eq:sigma}
 \sigma_\phi(X)=\sum_j A(X,e_j)d\phi(e_j)
\end{equation}
and its divergence
\begin{equation}\label{eq:tau}
 \ts(\phi)=\sum_i\left[
 \nabla_{e_i}^\phi\bigl(\sigma_\phi(e_i)\bigr)
 -\sigma_\phi(\nabla_{e_i}e_i)\right].
\end{equation}
These expressions are independent of the chosen orthonormal frame.

\begin{lemma}[First variation]\label{lem:variation}
For a smooth compactly supported variation $\phi_t$ with variational field
$V=\left.\partial_t\phi_t\right|_{t=0}$,
\begin{equation}\label{eq:variation}
 \left.\frac{d}{dt}\right|_{t=0}\Es(\phi_t;\Omega)
 =-\int_\Omega h(V,\ts(\phi))\dv,
\end{equation}
provided that the support of the variation is contained in $\Omega$.
Thus $\phi$ is symphonic if and only if $\ts(\phi)=0$.
\end{lemma}
\begin{proof}
Keep the domain frame fixed during the variation and write $u_i=d\phi(e_i)$.
Metric compatibility and the torsion-free identity along the variation give
\[
 \left.\partial_t A_{ij}(t)\right|_{t=0}
 =h(\nabla_{e_i}^\phi V,u_j)+h(u_i,\nabla_{e_j}^\phi V).
\]
Since $A_{ij}=A_{ji}$, differentiation of the energy density yields
\begin{align*}
 \left.\partial_t\left(\frac14\sum_{i,j}A_{ij}(t)^2\right)\right|_{t=0}
 &=\frac12\sum_{i,j}A_{ij}
 \bigl[h(\nabla_{e_i}^\phi V,u_j)+h(u_i,\nabla_{e_j}^\phi V)\bigr]\\
 &=\sum_{i,j}A_{ij}h(\nabla_{e_i}^\phi V,u_j)\\
 &=\sum_i h(\nabla_{e_i}^\phi V,\sigma_\phi(e_i)).
\end{align*}
Integrating by parts proves \eqref{eq:variation}; the boundary term vanishes
by compact support. Every smooth compactly supported section $V$ is realized
by a variation for sufficiently small $t$, using the exponential map near
the compact image of its support. The fundamental lemma of the calculus of
variations now gives the asserted equivalence.
\end{proof}
Define the symmetric two-tensors
\begin{align}
 Q_\phi(X,Y)&=h\bigl(\sigma_\phi(X),d\phi(Y)\bigr)
 =\sum_jA(X,e_j)A(Y,e_j),\label{eq:Q}\\
 \Ss&=\frac14qg-Q_\phi.\label{eq:S}
\end{align}
The matrix of $Q_\phi$ in an orthonormal frame is $A^2$. Therefore
\begin{equation}\label{eq:Qproperties}
 Q_\phi\ge0,\qquad\tr_gQ_\phi=q.
\end{equation}
For a covariant two-tensor $S$, we use
$(\diver S)(Y)=\sum_i(\nabla_{e_i}S)(e_i,Y)$.

\begin{lemma}[Conservation law and bounds]\label{lem:stress}
For every smooth map $\phi:M\to N$,
\begin{equation}\label{eq:divS}
 (\diver\Ss)(Y)=-h\bigl(\ts(\phi),d\phi(Y)\bigr).
\end{equation}
Moreover,
\begin{equation}\label{eq:stressbounds}
 \tr_g\Ss=\frac{m-4}{4}q,\qquad
 \|\Ss\|_{\mathrm{op}}\le\frac34q.
\end{equation}
In particular, a smooth symphonic map satisfies $\diver\Ss=0$.
\end{lemma}
\begin{proof}
Fix $x\in M$ and choose a local orthonormal frame with
$\nabla_{e_i}e_j=0$ at $x$. Write $u_i=d\phi(e_i)$. All computations
below are evaluated at $x$.
The symmetry of $A$, metric compatibility, and the symmetry of $B$ give
\begin{align}
 e_j\left(\frac q4\right)
 &=\frac12\sum_{i,k}A_{ik}\,e_j(A_{ik})\notag\\
 &=\sum_{i,k}A_{ik}h\bigl(B(e_j,e_i),u_k\bigr)\notag\\
 &=\sum_i h\bigl(\sigma_\phi(e_i),B(e_i,e_j)\bigr).
 \label{eq:densityderivative}
\end{align}
Differentiating $Q_\phi(e_i,e_j)=h(\sigma_\phi(e_i),u_j)$ yields
\begin{equation}\label{eq:divQ}
 (\diver Q_\phi)(e_j)=h\bigl(\ts(\phi),u_j\bigr)
 +\sum_i h\bigl(\sigma_\phi(e_i),B(e_i,e_j)\bigr).
\end{equation}
Subtracting \eqref{eq:divQ} from \eqref{eq:densityderivative} proves
\eqref{eq:divS}. The computation is tensorial, so it holds on all of $M$.
The trace identity follows from \eqref{eq:Qproperties}. If
$\mu_1,\ldots,\mu_m$ are the eigenvalues of $Q_\phi^\sharp$, then
$\mu_i\ge0$ and $\sum_i\mu_i=q$, so $0\le\mu_i\le q$. The eigenvalues of
$\Ss^\sharp$ are $q/4-\mu_i\in[-3q/4,q/4]$, which proves the operator
norm estimate, including at points where $q=0$.
\end{proof}

\section{The local soliton identity}
\begin{lemma}\label{lem:identity}
Suppose that \eqref{eq:soliton} holds and $\phi$ is symphonic. For every
compactly supported smooth real-valued function $\eta$,
\begin{equation}\label{eq:local}
 \int_M\eta^2\langle\D,Q_\phi\rangle\dv
 =-4\int_M\Ss\bigl(\nabla(\eta^2),\nabla f\bigr)\dv.
\end{equation}
Equivalently, the left-hand side is
\begin{equation}\label{eq:localexpanded}
 \int_M\eta^2\bigl[\lambda(m-4)-\Scal_g\bigr]q\dv
 +4\int_M\eta^2\langle\Ric_g,Q_\phi\rangle\dv.
\end{equation}
The identity remains valid for compactly supported Lipschitz functions $\eta$.
\end{lemma}
\begin{proof}
For a compactly supported smooth vector field $Y$, integrate the divergence
of $\Ss(Y,\cdot)^\sharp$. Since $\diver\Ss=0$, this gives
\[
 \int_M\langle\Ss,\nabla Y\rangle\dv=0.
\]
Taking $Y=\eta^2\nabla f$ yields
\begin{equation}\label{eq:test}
 \int_M\eta^2\langle\Ss,\nabla^2f\rangle\dv
 =-\int_M\Ss\bigl(\nabla(\eta^2),\nabla f\bigr)\dv.
\end{equation}
The soliton equation and Lemma~\ref{lem:stress} imply
\begin{align}
 4\langle\Ss,\nabla^2f\rangle
 &=4\lambda\tr_g\Ss-4\langle\Ss,\Ric_g\rangle\notag\\
 &=\lambda(m-4)q-q\Scal_g+4\langle\Ric_g,Q_\phi\rangle\notag\\
 &=\langle\D,Q_\phi\rangle.\label{eq:pairing}
\end{align}
Substitution in \eqref{eq:test} proves \eqref{eq:local}.

To justify the Lipschitz assertion, first use $Y=\chi\nabla f$ to obtain
\begin{equation}\label{eq:linearidentity}
 \int_M\chi\langle\D,Q_\phi\rangle\dv
 =-4\int_M\Ss(\nabla\chi,\nabla f)\dv,
 \qquad\chi\in C_c^\infty(M).
\end{equation}
For compactly supported Lipschitz $\eta$, the function $\chi=\eta^2$ is
also compactly supported and Lipschitz. Choose a relatively compact open
neighborhood of its support. A finite partition of unity and mollification
in coordinate charts produce smooth functions supported in this neighborhood
and converging to $\chi$ in $W^{1,1}$. All coefficients in
\eqref{eq:linearidentity} are bounded on its compact closure. Hence both
integrals converge, and \eqref{eq:linearidentity} holds for $\chi=\eta^2$.
Finally, $\nabla(\eta^2)=2\eta\nabla\eta$ almost everywhere. This argument
requires no estimate for the second derivatives of the cutoff.
\end{proof}

\section{Proof of the Liouville theorem}\label{sec:mainproof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first assume that $\D\ge0$ throughout $M$.

\emph{Step 1: removal of the cutoff term.}
Let $r(x)=d_g(o,x)$. For $R>0$, define
\begin{equation}\label{eq:cutoff}
 \eta_R(x)=
 \begin{cases}
 1,&r(x)\le R,\\
 2-\dfrac{r(x)}R,&R<r(x)<2R,\\
 0,&r(x)\ge2R.
 \end{cases}
\end{equation}
The distance function is Lipschitz and $|\nabla r|\le1$ almost everywhere.
Thus $0\le\eta_R\le1$ and $|\nabla\eta_R|\le R^{-1}$ almost everywhere;
its gradient vanishes off $B_{2R}\setminus B_R$ up to a set of measure zero.
Completeness and the Hopf--Rinow theorem imply that $\overline{B}_{2R}$ is
compact. Therefore $\eta_R$ is an admissible test function in
Lemma~\ref{lem:identity}. By \eqref{eq:stressbounds},
\begin{align}
 \left|4\int_M\Ss\bigl(\nabla(\eta_R^2),\nabla f\bigr)\dv\right|
 &\le6\int_M\eta_R|\nabla\eta_R|\,|\nabla f|\,q\dv\notag\\
 &\le\frac6R\int_{B_{2R}\setminus B_R}|\nabla f|\,q\dv
 \longrightarrow0.\label{eq:boundary}
\end{align}
The last limit is precisely assumption \eqref{eq:tail}.

\emph{Step 2: pointwise vanishing of the contraction.}
Set $F=\langle\D,Q_\phi\rangle$. Both tensors are positive semidefinite,
so $F\ge0$. Indeed, in an orthonormal eigenbasis of $\D^\sharp$ with
eigenvalues $d_i\ge0$, one has
$F=\sum_i d_iQ_\phi(e_i,e_i)\ge0$.
Fix $L>0$. For $R>L$, the cutoff equals one on $B_L$, and hence
\begin{align}
 0\le\int_{B_L}F\dv
 &\le\int_M\eta_R^2F\dv\notag\\
 &=-4\int_M\Ss\bigl(\nabla(\eta_R^2),\nabla f\bigr)\dv\notag\\
 &\le\left|4\int_M\Ss\bigl(\nabla(\eta_R^2),\nabla f\bigr)\dv\right|.
 \label{eq:fixedball}
\end{align}
Letting $R\to\infty$ gives $\int_{B_L}F\dv=0$ by
\eqref{eq:boundary}. Since $L$ is arbitrary and $F$ is continuous and
nonnegative, $F$ vanishes everywhere. This argument does not require a
prior assumption that $F\in L^1(M)$.

\emph{Step 3: the algebraic conclusion.}
Fix $x\in M$ and diagonalize $\D_x^\sharp$ in a $g$-orthonormal basis.
Since the matrix of $Q_\phi$ is $A^2$, the equality $F(x)=0$ becomes
\begin{equation}\label{eq:algebra}
 0=\sum_{i=1}^m d_i\sum_{k=1}^m A_{ik}^2.
\end{equation}
Every summand is nonnegative. If $d_i>0$, then $A_{ik}=0$ for every $k$.
In particular, $|d\phi_x(e_i)|_h^2=A_{ii}=0$. Thus $d\phi_x$ vanishes
on $\im\D_x^\sharp$, and $d\phi_x\circ\D_x^\sharp=0$. Rank-nullity gives
\[
 \rank d\phi_x\le m-\dim\im\D_x^\sharp=\dim\ker\D_x^\sharp.
\]
This proves the semidefinite conclusion. If $\D$ is positive definite at
every point, its image is all of $T_xM$, so $d\phi=0$ on $M$.
A connected smooth manifold is connected by piecewise smooth paths. Along
any such path $\gamma$, the derivative of $\phi\circ\gamma$ is zero;
therefore $\phi$ is constant.

If $\D\le0$ throughout $M$, repeat Steps 2 and 3 with $-\D$.
The corresponding integral identity is the negative of \eqref{eq:local},
and its right-hand side still tends to zero by \eqref{eq:boundary}.
This proves the rank conclusion for negative semidefiniteness and constancy
for negative definiteness.
\end{proof}

\section{The finite-energy corollary}\label{sec:finiteproof}
\begin{proposition}[Sufficient conditions for the annular hypothesis]\label{prop:tail}
Each of the following conditions implies \eqref{eq:tail}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item $|\nabla f(x)|\le C(1+r(x))$ and $\Es(\phi)<\infty$;
\item $|\nabla f|\le C$ and $\Es(\phi;B_R)=o(R)$ as $R\to\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
In case \textup{(i)}, for $R\ge1$,
\begin{align*}
 \frac1R\int_{B_{2R}\setminus B_R}|\nabla f|\,q\dv
 &\le\frac{C(1+2R)}R\int_{M\setminus B_R}q\dv\\
 &\le3C\int_{M\setminus B_R}q\dv\longrightarrow0.
\end{align*}
Indeed, $q\in L^1(M)$ and the balls exhaust $M$, so the last integral tends
to zero by dominated convergence. In case \textup{(ii)},
\[
 \frac1R\int_{B_{2R}\setminus B_R}|\nabla f|\,q\dv
 \le\frac{4C}{R}\Es(\phi;B_{2R})\longrightarrow0,
\]
because $\Es(\phi;B_{2R})=o(2R)=o(R)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Let $K=\sup_M|\Ric_g|_g<\infty$. The soliton equation gives
\[
 \|\nabla^2f\|_{\mathrm{op}}
 \le|\lambda|+\|\Ric_g\|_{\mathrm{op}}
 \le|\lambda|+K=:C_0.
\]
Fix $x\in M$. Completeness gives a unit-speed minimizing geodesic
$\gamma:[0,r(x)]\to M$ from $o$ to $x$. Let
$P_t:T_oM\to T_{\gamma(t)}M$ be parallel transport along $\gamma$.
The vector-valued function $v(t)=P_t^{-1}\nabla f(\gamma(t))$ satisfies
\[
 v'(t)=P_t^{-1}\bigl(\nabla_{\dot\gamma(t)}\nabla f\bigr),
 \qquad |v'(t)|\le C_0.
\]
Integrating, and using that parallel transport is an isometry, yields
\begin{equation}\label{eq:gradientgrowth}
 |\nabla f(x)|\le|\nabla f(o)|+C_0r(x)\le C(1+r(x)).
\end{equation}
Finite symphonic energy and Proposition~\ref{prop:tail}\textup{(i)} now
imply \eqref{eq:tail}. Apply Theorem~\ref{thm:main}.
\end{proof}

\section{Spectral formulation and scope}
\begin{corollary}[Equivalent spectral criterion]\label{cor:spectral}
Under the geometric and annular assumptions of Theorem~\ref{thm:main}, let
$\rho_{\min}(x)$ and $\rho_{\max}(x)$ denote the least and greatest eigenvalues
of $\Ric_g^\sharp$. Either one of the conditions
\begin{align}
 \lambda(m-4)-\Scal_g+4\rho_{\min}&>0\quad\text{everywhere on }M,
 \label{eq:spectralpositive}\\
 \lambda(m-4)-\Scal_g+4\rho_{\max}&<0\quad\text{everywhere on }M
 \label{eq:spectralnegative}
\end{align}
implies that $\phi$ is constant. The annular assumption can be replaced by
\eqref{eq:finite}.
\end{corollary}
\begin{proof}
The eigenvalues of $\D^\sharp$ are
$\lambda(m-4)-\Scal_g+4\rho_i$. Thus \eqref{eq:spectralpositive} is equivalent
to positive definiteness, and \eqref{eq:spectralnegative} to negative
definiteness. Apply Theorem~\ref{thm:main}, and use
Corollary~\ref{cor:finite} when \eqref{eq:finite} is assumed.
\end{proof}

\begin{remark}[Semidefiniteness and the critical dimension]
The rank conclusion is pointwise. It does not, by itself, prove constancy
from definiteness at a single point. If the definite points are dense and
$\D$ has one fixed semidefinite sign throughout $M$, then \eqref{eq:rank}
and continuity of $d\phi$ do imply constancy. Furthermore,
\[
 \tr_g\D=(m-4)(m\lambda-\Scal_g).
\]
When $m=4$, a semidefinite $\D$ must therefore vanish identically.
The definiteness criterion has no instances in that dimension, and the
semidefinite rank bound then imposes no additional restriction.
\end{remark}

\begin{remark}[The hypothesis at infinity]
Theorem~\ref{thm:main} requires only the annular condition \eqref{eq:tail}.
Finite energy and bounded Ricci curvature are sufficient conditions, not
additional hypotheses of that theorem. The limit in \eqref{eq:tail} may
also be required only along a sequence $R_j\to\infty$: the fixed-ball
argument applies along the same sequence. No estimate for
$\nabla^2\eta_R$ or $\Delta\eta_R$, and no global integrability assumption
on second derivatives of $\phi$, is used.
\end{remark}
\end{document}